\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polynomial-Time Recognition of Rank-Four Segment Representations},
pdfauthor={Chia Chuan Hsu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{Polynomial-Time Recognition of Rank-Four Segment Representations}
\author{Chia Chuan Hsu}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give polynomial-time recognition of non-strict
straight-segment representations of hypergraphs with
rank at most four and vertex degree at most two,
answering the remaining case posed by Dobler,
Kobourov, Mondal and N\"ollenburg. The algorithm
reduces to a simple contact carrier and separates
at cuts of at most two contacts. Three- and
four-contact cuts in the remaining dense carriers
give affirmative instances. The four-contact step
uses completion by pairs or a triangle, as well as
exact port-type certificates for four and five supports.
Carriers with larger cuts use the quartic
classification and a one-contact deletion theorem.
Affirmative instances have rational coordinates.
\end{abstract}

\begin{theorem}\label{thm:main}
There is a deterministic polynomial-time algorithm
to recognize hypergraphs of rank at most four and
maximum vertex degree at most two whose distinct
vertices and distinct hyperedges can be represented
by distinct planar points and distinct closed straight
segments, with a point on a segment exactly for
the prescribed incidences. The segments may cross
and overlap. Every affirmative instance has a
rational representation.
\end{theorem}

The line-order reduction, the geometric gluing
arguments and the finite certificates are used in
the proof of Theorem~\ref{thm:main} in
Section~\ref{sec:recognition}.

\section{One-contact deletion at essential cut size six}

A carrier is a simple graph. Its vertices are
supporting lines, each edge marks the intersection
of its two endpoint lines, and each support is free
or prescribes a split into two blocks of at most
two marks. The blocks are strictly separated on the
line, in either orientation. A generic drawing
has all lines distinct and nonparallel and no
triple concurrence. The reduction of~\cite{orders}
handles distinct points and closed segments, with
overlap and ordinary crossing permitted and with
exactly the designated point--segment incidences
as in Dobler et al.~\cite{dobler}. An essential cut
has at least two supports on each shore. Contact
deletion removes the mark and restricts the splits,
keeping the two supports.

\begin{theorem}\label{thm:deletion}
Let \(G\) be a connected simple four-regular carrier
on at least seven supports with all essential cuts
of size at least six. For any split profile on
\(G\) and any one marked edge \(e\), the profile
on \(G-e\) has a generic rational realization.
\end{theorem}

\begin{proof}
A positive closed profile restricts to a positive
deletion. This includes every profile with a free
support by~\cite[Theorem 1]{six}. For a negative full
profile use the exhaustive cases of that theorem.
There are just the following possibilities:
an obstructed full split of a cycle square; an odd
near/far square on at least seven old supports with
two consecutive-centered far contacts subdivided
by one common support; an even rewiring with one
private support; and the seven-support profile with
paths \(01,23\) in one trail and the four-parallel
exception in the other. The first family includes the
two simple spanning cycles case of~\cite{cluster}.
For the one-simple/one-private case the list is
\cite[Corollary 13]{subdivision}. The last family is
\cite[Theorem 2]{six}. The two-one-private exceptions
use six supports, so they do not enter.

Both repeated-support families are themselves
full splits of cycle squares. In old near
order take the affected contacts to be
\(\{-1,1\}\) and \(\{0,2\}\). They are removed
and \(W\) is joined to \(-1,0,1,2\).
Insert \(W\) between \(0,1\) in the near
cycle. The edge \(01\) becomes distance two.
The two removed edges become distance three,
all other distances one or two persist, and
the four new edges are the distance-one and
distance-two contacts of \(W\). This is
exactly the enlarged cycle square. The old
supports \(0,1\) have the mixed split \(X\)
in the enlarged near order; every other old
support has the near/far split \(N\).
The new support \(W\) has \(X\) in the odd
subdivision and \(N\) in the even rewiring.
In each case there are an odd number of \(N\)'s
and no \(S\); the notation and classification
are those of~\cite[Theorem 33]{cycle}.

Thus every negative case above is a cycle square
or the stated seven-support profile. For the
cycle squares apply~\cite[Corollary 34]{cycle}.
Section~\ref{sec:replay} gives the exact
seven-support check.
\end{proof}

\begin{corollary}\label{cor:nearquartic}
Consider a connected simple carrier with exactly two
cubic supports and all others quartic, with every
essential cut of size at least five. Every profile
is realizable on at least seven supports. At five
supports the graph is \(K_5\) minus one edge and
exactly 18 of its 243 full profiles are negative.
At six supports the graph is the octahedral graph
minus one edge and exactly two of its 729 full
profiles are negative. A free support permits a
rational realization in either small case.
\end{corollary}

\begin{proof}
The two cubic supports cannot be adjacent since
their two-support shore would have cut size four.
Add their edge in the singleton slots, leaving a
free support free. Every old five-cut separates
the two odd-degree vertices, so its size increases
to six. Other essential cuts already have size
at least six. Apply Theorem~\ref{thm:deletion}
when there are at least seven supports.

There are no smaller carriers than five supports
with these degrees in a simple graph. A simple
quartic completion on five supports is \(K_5\),
and on six supports its complement is a perfect
matching. The small checks use these two
graphs and the existing exact order catalogues
of~\cite{small}. For each full profile the replay
verifies rational line coordinates or checks a
parity refutation of its block comparisons using
the necessary sign equations in~\cite{chart}.
The free-support case applies the positive free
quartic completion of~\cite[Theorem 1]{six} and
then deletes its added contact.
\end{proof}

\section{The four-port pairing criterion}

A Laman circuit \(S\) has \(2|S|-2\) edges and every
proper subset \(X\) of at least two vertices has at
most \(2|X|-3\) induced edges. Here four supports
have degree three in \(S\), called ports, and all
other supports have degree four. A pairing
completion adds two fresh disjoint edges matching
the four ports, with each new edge entering
the slot of its port. We use the cut threshold
of six. The pairing is a version of the known
degree-four splitting-off theorem of Fleischner,
Genest and Jackson~\cite{fgj}, also stated as the
partner criterion in~\cite[Lemma 6 in TR-2022-13]{jordan}.
To obtain that formulation, add a marker \(v\)
joined to the four ports. This graph is
essentially six-edge-connected, since the shore
not containing \(v\) of each essential cut is
a proper subset of \(S\), and its Laman bound
gives at least six outgoing edges in the new
quartic graph. A partner of \(v\) shares its
other three neighbors. In \(S\) such a partner
is the center of the port claw, or any other
vertex of the four-support \(K_4\). We give the
cut proof in the present notation and use a
geometric condition on the newly drawn contacts.

\begin{theorem}\label{thm:pairing}
For \(|S|\ge5\), a pairing completion with every
essential cut of size at least six exists if and
only if the four ports do not induce a claw. If
\(|S|=4\), the circuit is \(K_4\) and no pairing
completion uses fresh edges.
\end{theorem}

\begin{proof}
For either shore \(X\) of an essential cut, let
\(p_X\) be its number of ports. Counting degrees
and induced edges yields
\[
 |\delta_S(X)|=4|X|-p_X-2|E(X)|\ge 6-p_X .
\]
The same estimate on the complementary shore
gives bounds using \(4-p_X\). Thus a four-cut
splits the ports two and two. Both shores are
Laman-tight, meaning they have exactly
\(2|X|-3\) induced edges. A five-cut splits the
ports one and three by parity. Any matching
raises a five-cut to six. It raises a four-cut
by two exactly when the pairing differs from
the port partition of the cut.
Call each such two-and-two partition forbidden.
If a candidate matching contains an existing
port edge \(AB\), its partition \(AB\mid CD\)
is forbidden by the shore \(\{A,B\}\), which has
cut size four. There are no other causes
of failure of the completion.

Suppose two different partitions are forbidden,
witnessed by shores \(X,Y\) of size-four cuts,
with labels \(AB\mid CD\) and \(AC\mid BD\).
The four intersection regions of \(X,Y\) and
their complements have one port each. For each
diagonal pair of regions, their cut sizes add to
at most eight, by submodularity or posimodularity
of the cut function. A nonsingleton region has
cut at least five by the displayed bound; its
complement contains the other three ports.
A singleton has cut three. Thus each diagonal
pair contains a singleton. The two selected
singletons are adjacent regions. Together they
form an entire shore of one of the two cuts.
They must have a port edge because their
combined cut size is four.

If all three partitions are forbidden, at least
two of them therefore include an existing edge.
Edges belonging to different partitions share a
port, say \(AB,AC\). Consider the Laman-tight
shore of the third cut containing \(A,D\).
If its size were at least three, it would have
minimum internal degree at least two: deleting
an internal vertex of degree at most one from a
tight set of size at least three violates the
Laman bound on the resulting set. But \(A\)
already has two neighbors outside, so its internal
degree is at most one. This shore is \(\{A,D\}\),
so \(AD\) exists. A leaf edge, say \(BC\),
would make the triangle on \(A,B,C\) have
cut size three, although its complementary
shore is of size at least two with one port
and must have cut size at least five. Thus the
ports induce a claw. Conversely a claw makes a
fresh matching impossible. The four-support
case follows from the degrees.
\end{proof}

\section{Gluing with two virtual corners}

Consider a four-contact cut with one shore \(S\)
having four distinct receiver supports \(a_i\).
On the opposite shore \(T\), allow each receiver
to occur at most twice. Each crossing edge
indicates a waiting position on both receivers.
A virtual corner \(ij\) is a generic drawing of
the restricted \(S\) in which the intersection of
\(a_i,a_j\) is permissible in both waiting positions.
It may be an existing mark, provided restoring
the contacts in its neighborhoods preserves all
strict block comparisons. The choice of drawing
can depend on the corner. All untouched internal
marks of a shore are retained. The returning
several marks may be placed beyond its old
marks in compatible tails.

\begin{lemma}\label{lem:corners}
If the matching shore admits two different virtual
corners and the other shore admits a generic
drawing, the complete profile has a generic
rational realization.
\end{lemma}

\begin{proof}
First extend the single-corner proof of~\cite{corner}
to the case where the complement of the chosen
corner uses two different receivers on the other
shore. Supports with no mark and no port can
be put back generically after the gluing. Choose the two source corner points
finite in their waiting positions. Choose the
two complementary source points sufficiently far
on their different lines in admissible tails.
They and the bounded points can be chosen
simultaneously when receivers repeat: if a
receiver has two slots in different blocks
give the two points opposite tails; if they are
in the same block give them the same tail and
put the far one beyond the finite one. The source
lines of the complementary pair are nonparallel,
so their connecting line has all bounded points
on the same side for sufficiently large tail
parameters. This is exactly the positive
first barycentric weight used in the projective
construction of~\cite{corner}. A receiver
common to a bounded and a far point causes no
change to that calculation. When there is a
mixed coincidence of lines at the limit, pivot
the matching shore about its own individual
contact points. Each of its supports has only
one such point. Perturb generically as in the
original proof. This already covers the
multiplicities \(1,1,1,1\) and \(2,1,1\),
since for the latter there is at most one
corner whose complement uses the repeated line.

In multiplicity \(2,2\), the same argument
applies if a corner uses one index of each repeated
pair. Otherwise the two corners are the two
repeated pairs. Each pair can be placed in the
same tail when both its contacts belong to
one block. If the contacts occupy different
blocks, use opposite tails. At a free receiver
one may use the same tail. These choices
are valid whether the receiver has one or
two surviving old contacts, or is free with
no old mark.

\emph{Both pairs use the same tail on their
respective lines.} Use one corner at \(P\).
Choose points \(C,D\) in the target waiting
positions of the other pair, with \(P,C,D\)
noncollinear. On the line \(CD\), choose a
point \(O'\) beyond both \(C,D\). Through \(O'\)
take a line close to \(O'P\) whose two
intersections near \(P\) on the corner receivers
are distinct and on the same side of \(O'\).
These target lines meet at \(O'\).
Map the two distinct repeated lines to these
target lines by an affine map taking their
intersection \(O\) to \(O'\).
The two axial scales and signs are independent.
Take the scales small enough that all old
points are close to \(O'\); choose signs placing
the source slots in the two target tails.
The four cross contacts then belong to their
prescribed blocks, and the old source orders
are unchanged.

\emph{One pair uses opposite tails.} Choose
the corner for the other, same-tail pair.
In the source, let \(O\) be the intersection
of the two repeated lines. Along the
opposite-tail line, choose two vectors
from \(O\) with negative and positive
parameters. On the other line choose
two vectors on the same tail, one strictly
closer to \(O\) than the other. The
nearer label is strictly interior to
the triangle formed by the farther point
and the opposite pair. This follows since
the nearer point is a strict convex
combination of the farther point and \(O\),
and \(O\) is interior to the opposite-pair
segment. Both labels can be the nearer one.

In the target, choose the other two contacts
\(C,D\) so \(P,C,D\) are noncollinear at the
corner \(P\). Move the two contacts independently
along their transverse corner lines close to \(P\).
Their difference can point in any prescribed
direction because the line directions are
independent. Choose the difference of the nearer
and farther label along an interior direction
of the cone from \(P\) to \(C,D\), and
take the moves sufficiently small. Then
the target nearer label is strictly interior
to the triangle of the other three. The
four-frame map from the source to the target
is a projectivity with positive denominator
on the source contact hull~\cite{cuts}.
In particular its denominator at \(O\) is
positive, since \(O\) lies on the segment
between the opposite pair. Scale the
four chosen source points uniformly
away from \(O\). The projectivity for
these scaled points is the original
projectivity composed with the inverse
scaling, so its denominator is also
positive on all fixed source marks
for sufficiently large scale. The transported
old layout and all waiting positions retain
the required orders.

\emph{Both pairs use opposite tails.}
Use a corner on the repeated shore, at
the intersection of its two receiver lines.
On each such receiver select one slot
which admits a point there and choose
the other contact far in the opposite slot.
For internal marks in both blocks, the
union of the two permitted open half-lines
covers every point because the two old
blocks are separated. With just one
nonempty block, use its slot if the
intersection equals the only surviving
mark and otherwise choose the block that
fits. If the intersection is already
a mark, use the same block and take
the nearby replacement strictly separated
from the other block. The two points
for the other slots and the corner are
noncollinear. Apply the projective
corner construction with the original
matching shore as the moving source.
The target now uses the same two
receivers for the close and far contacts,
so at the end pivot the moving source
lines, which each have only one cross
contact. The other constructions pivoted
the original matching shore. In every
case the internal orders are strict,
and generic rational perturbations
give the original incidence system.
\end{proof}

\begin{corollary}\label{cor:fourcut}
Let \(S\) be a Laman circuit shore of a four-contact
cut with four distinct cubic ports, quartic
elsewhere, and \(|S|\ge7\). Suppose its ports do
not induce a claw and the opposite shore has at
most two cut contacts on each support. Then the
complete profile is realizable exactly when the
opposite restricted shore is realizable.
\end{corollary}

\begin{proof}
Fill the two independent pairing edges of
Theorem~\ref{thm:pairing} in the slot of their
ports. For any one edge of the pairing,
delete the other one. Theorem~\ref{thm:deletion}
gives a generic rational layout of this
single-edge completion. Thus the two
different pairs are drawable corners even
if the two-edge completion itself is negative.
Lemma~\ref{lem:corners} gives the forward
construction from the opposite shore,
and necessity follows by restriction.
\end{proof}

This criterion applies to a smallest shore of
an essential four-cut in a simple connected
quartic carrier with no essential cut below four.
Indeed the chosen shore has at least four supports.
If one support accounts for two or more crossing
contacts, removing it from that shore gives a
cut of size at most four with smaller nonsingleton
shore, a contradiction. Thus the ports are
distinct and the edge count and minimality of
the cut make the shore a Laman circuit.
On the other shore no receiver has three cut
contacts, since moving such a receiver across
would create a cut of size at most two and the
other shore also originally had at least four
supports. For a nearquartic carrier with no smaller
essential cut, the same argument holds for a
smallest all-quartic four-cut shore. An essential
four-cut leaves the two cubic supports together
by parity, so such an all-quartic shore exists.
The opposite shore then can have size two,
in which case its two cubic supports are adjacent
and have two crossing edges each. If its size
is at least three, moving a vertex with three
cross contacts would again contradict the
minimum cut bound.

\section{Restoring the center of a claw}

\begin{lemma}\label{lem:switch}
Let a simple quartic carrier on at least six
supports have every essential cut of size at
least six. Suppose it has a triangle with its
two triangle contacts in different blocks at
each support. Fix all splits except at one
support of the triangle. At least one of its two
possible splits that separate the triangle
contacts gives a realizable profile.
\end{lemma}

\begin{proof}
The six-support carrier is the octahedron.
The finite check uses its rational catalogue:
in every negative full profile with such a
triangle, replacing the split at any one of
its three supports by the other separating
split is positive. This checks 1,176 switches.

For at least seven supports use the negative
families in the proof of Theorem~\ref{thm:deletion}.
In a cycle square, a different split replaces
an \(N\) by an \(X\), an \(X\) by an \(N\), or
introduces an \(S\). Each change eliminates
the obstruction in~\cite[Theorem 33]{cycle}.
In any negative two-trail profile, changing
a split at a support shared by its two
trails merges them into one, which is
positive. So it remains to check its private
supports.

In the seven-support negative, the two blue
private supports have splits \(02\mid13\) and
\(03\mid12\) and the two red paths use \(01\)
and \(23\). At either blue private support,
one switch makes the two blue partitions
equal and splits its trail. The other takes
\(01\mid23\) and makes neither opposite
blue pair a red path, so it is positive by
\cite[Theorem 2]{six}. The red private support
cannot be the tested vertex: its triangle
would use two taps in the same red path
since \(01,23\) are the only edges between
taps. At those two taps the triangle contacts
are in the same block. This completes the
check of all negative cases.
\end{proof}

\begin{theorem}\label{thm:claw}
In the four-port Laman circuit of
Theorem~\ref{thm:pairing}, suppose the ports
induce a claw. Every profile admits two
different virtual corners.
\end{theorem}

\begin{proof}
At six supports this is included in the
six-support circuit checks in
Section~\ref{sec:replay}. A claw needs at least
six supports: its three leaves each have
two neighbors outside the claw. From
now on let \(S\) have at least seven supports.
Write \(A\) for its center and \(B,C,D\)
for its leaves. In the block prescription
on \(A\), its external contact will share
a block with \(AB\), after naming that leaf
\(B\). At any free support temporarily
choose a full split to fix the roles.

Form \(J\) by removing \(A\) and adding
the triangle \(BCD\). This is the triangle
completion of~\cite[Lemma 3.2 in the preprint]{fgj}.
For completeness, add the marker vertex
\(v\) to \(S\) as above. Now \(v,A\) have
the same three neighbors other than each
other. No leaves are adjacent in \(S\).
For any essential cut of \(J\), put both
removed supports \(v,A\) in the shore
containing a majority of \(B,C,D\).
When the other shore contains a single leaf,
the two added triangle edges across the cut
replace the two edges to \(v,A\); if it
contains no leaf, neither set contributes.
The essentially six-edge-connected
quartic graph \(S+v\) thus gives the
same lower bound for \(J\).

For a desired corner \(UV\) between a
pair of leaves, let \(R\) be the third
leaf. In \(J\), use the mark \(UV\) in
both external slots. At \(U,V\), assign
their respective contacts with \(R\)
to their \(A\)-slots. On \(R\) use a
free support if \(R=B\) or if \(R\)'s
old \(A\) and external slots were in
the same block. Either case gives a
positive completion by the free-support
case of~\cite{six}. Otherwise, \(R\ne B\)
and \(R\) is mixed, with its \(A\) and
external slots different. Assign
its contact with the other leaf besides
\(B\) to the \(A\)-slot, and \(RB\)
to the external slot.

Given a drawing of this completion,
reinsert \(A\) very near the line
of \(R\), pivoted through a point
\(Z\) on \(R\). The contacts on the
other two leaves approach their former
triangle contacts with \(R\), which are
no longer marked. The contact \(AR\)
at \(Z\) can lie arbitrarily far in
its allowed end at \(R\). This maintains
its split, using the two fixed old contacts
with the interior of the shore. If
\(R=B\), take \(Z\) extreme relative
to the two other limits on \(R\).
If \(R\ne B\) is free in the completion
because its slots were in the same block,
take \(Z\) far on the side of \(RB\)
containing the other old triangle contact.
This is always allowed for its restored
\(A\)-slot, since both external and \(A\)
can be placed on either end of the old
other block. If \(R\ne B\) is mixed,
the prescribed \(A\)-end is on this
same side of \(RB\), by its split in
\(J\). In all cases \(AB\) is extreme
on the new line, leaving its correct
external slot open. All used restrictions
are strict, so rational generic perturbation
works. The contact \(UV\) serves as the
virtual corner. No new true marks besides
the original three at \(A\) remain.

Taking \(R=B\) always supplies corner \(CD\).
If \(B\) shares its external slot with
\(AB\), then \(AB\) itself is a second
corner. If \(C\) or \(D\) has its two slots
in the same block, take it as \(R\) to
obtain another corner. It remains that
all three leaves are mixed. The two
completions for corner \(BC\) with \(R=D\)
and corner \(BD\) with \(R=C\) agree
at \(C,D\) and differ only at \(B\).
At each leaf the triangle contacts are
in different blocks. Lemma~\ref{lem:switch}
gives a positive drawing of at least
one completion. This supplies the second
corner.
\end{proof}

\begin{corollary}\label{cor:alllarge}
For any four-port Laman circuit shore with
at least six supports, the full profile
across the cut is realizable if and only
if the opposite restricted shore is
realizable, provided no opposite support
receives more than two cut contacts.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:claw} for a claw,
Corollary~\ref{cor:fourcut} otherwise
from seven supports, and the exact
six-support corner certificates for
all remaining six-support shores. The
construction uses Lemma~\ref{lem:corners}.
\end{proof}

\section{The two small shores with repeated receivers}

\begin{theorem}\label{thm:small}
A four-port \(K_4\) shore or five-support wheel
factors a four-contact cut whenever the opposite
shore has at most two cut contacts per receiver.
In other words, every generic drawing of its
opposite restriction can be used up to an
affine or positive-chart projective change and
arbitrarily small generic perturbation.
\end{theorem}

We use the full four- and five-line
catalogues~\cite{orders} and a separate
table of actual points in open waiting
positions. For a port on a cubic support
with a prescribed split, the singleton
old mark identifies the block for the
fourth mark. A free support can use
either choice. Each set of four generic
port points has one of seven affine types:
its unique interior label \(I_i\), or a
convex order up to reflection.
At a four-port drawing the points can
be chosen independently in their open
waiting positions. Thus, after any
strict type is witnessed, further
arbitrarily small perturbation can
avoid parallel lines joining any
prescribed two disjoint pairs. For example,
fix three points off the other port
supports, and vary the fourth along
its support, avoiding at most one
value of that parameter.

The exact table has 528 witnesses on
81 \(K_4\) profiles and 1,698 witnesses
on 243 wheel profiles, one per
witnessed type. Each witness checks
the four placed points and every local
block, as well as genericity and its
strict affine type. These positive
certificates establish the following:
\begin{enumerate}
\item Each profile has at least two convex types.
\item Each has all three convex types or all
four interior labels. Every wheel and every
\(K_4\) with no virtual corner has all four
interior labels.
\item If a pair of labels has neither of its
interior types in the certificate, the
other pair is a mutual pair in a \(K_4\).
Its existing intersection is a virtual corner.
\end{enumerate}
Here a mutual pair means that each port
chooses the other as its singleton old
mark. It can therefore receive its respective
new marks arbitrarily close to their old
intersection.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
\emph{All receivers distinct.}
The wheel has at least five
of the seven distinct affine types of
distant port points for every profile.
The four-ray criterion of~\cite[Theorem 6 and Corollaries 8--9]{cuts} then
applies against any matching shore, which
has at least three types.

For \(K_4\) encode each port by the other
line whose mark shares its waiting block.
If there is a mutual pair, its existing
mark is a virtual corner. Otherwise this
map is a directed four-cycle, or a
three-cycle with one incoming tail.
The exact four-line catalogue checks
the two representatives
\[
 (1,2,3,0)\quad\hbox{and}\quad(1,2,0,0)
\]
on port labels \(0,1,2,3\). The witnessed
ray types below come from enclosing frames.
The first has six types in their union.
The second has the interior types
\(I_2,I_3\) and the convex orders
\(0123,0132\), up to common reversal.
An open half-plane frame on the opposite
matching shore has four types, so intersects
either union. An enclosing frame there
cannot give the disjoint triple
\(I_0,I_1,0213\) in the second case:
its two interior labels must be adjacent
in its convex order. The two triangulations
by diagonals give one omitted label from
each opposite pair. In the order \(0213\)
the labels \(0,1\) are opposite. Thus
the two unions also match any enclosing
opposite frame.

\emph{One repeated receiver.}
First suppose its two contacts are in
different blocks. Choose them in
opposite tails measured from a point
\(O\) on that line. The other two rays are
nonparallel and are transverse to the
repeated line. Such a ray frame supplies
at least one convex type and at least
one strict interior type. If the other
two rays point into the same side
of the line, pick points on them at
equal positive transverse height to
obtain a convex type, using the two
opposite anchors on the repeated
line as the base. One can also pick
one shorter and the other taller
and choose the base wide enough for
the lower point to be strictly inside
the triangle formed by the higher point
and the base. If the directions are
on opposite sides, their two points
form a segment meeting the repeated
line at a point other than \(O\). A
base that contains this intersection
strictly between its endpoints yields
a convex quadrilateral with crossed
diagonals. Shorten the base on the
side of that intersection to put that
endpoint strictly inside the triangle of
the other three. The location of \(O\)
in the base segment is preserved.
The two nonparallel receiver lines
can be offset from \(O\) by bounded
amounts. Uniform scaling of the
strict ray witness, followed by
these offsets, preserves its type.

By property 2 one of these types
has an actual target port witness.
Map the opposite shore by the
four-frame projectivity. In the
limiting normalized ray frame, \(O\)
is on the base segment and the map's
denominator at \(O\) is positive.
As the source points tend to their
ray positions after normalization,
the denominator is continuous up to the
positive choice of scale in the four-frame
formula. The fixed marks of the
moving shore approach \(O\) in the
same normalization. Hence the chart
is positive at all of them for a
sufficiently large finite scale.

Now suppose the repeated receiver puts
both contacts in the same block, or is
free. It can choose either common tail.
At least one of the two arrows on its line
forms an open half-plane frame with the
other two rays. If a target layout also
supplies an open frame, use affine
far-tail gluing~\cite{cuts}, with the
two marks in that same tail. In the
\(K_4\) catalogue every profile with a
mutual pair supplies an open frame.
Thus any remaining \(K_4\) and every
remaining wheel supplies all four
actual interior types. If the other
choice of repeated arrow encloses
zero with the other two, choose the
nearer repeated anchor to be interior
to the triangle of the other three.
Its ray frame can be scaled and safely
mapped to the actual target witness.

In the only remaining case both choices
of source arrow are open. The repeated
arrow cannot be between the two distinct
arrows within their half-plane: if it
were in the interior of their positive
cone, its reverse would enclose zero
with them. Hence it is an extreme
slope. Project in a half-plane chart
by \((x,y)\mapsto(y/x,1/x)\). Two
source points have the same extreme
abscissa, the other extreme occurs
once, and the remaining single point
has middle abscissa. Arbitrary positive
ordinates give the middle label's
interior type and two convex types,
by putting it inside, above or below
the triangle of the extreme points.
These three types intersect any
five-type wheel spectrum or six-type
\(K_4\) spectrum. For the four-type
\(K_4\) spectrum above, the missing
three types include only one convex
type and cannot cover these three.
The chosen target frame encloses the
origin, so it can be moved in a
positive chart to the opposite
shore's far port points.

\emph{Two repeated receivers.}
If both pairs use opposite tails,
use the corner on the repeated shore
from the corresponding part of
Lemma~\ref{lem:corners}.
If both pairs can use same tails,
choose an actual convex target type
in which the two input pairs are
boundary edges of the quadrilateral.
Only one of the three convex types
uses them as diagonals, so property 1
suffices. The lines of the two pairs
meet outside both segments. Use an
affine map through that intersection
with two independent sign and scale
choices. It moves each pair arbitrarily
far into the corresponding tail on
the fixed opposite shore.

If one pair uses opposite tails and
the other a same tail, take an actual
target type with an interior label
of the same-tail pair, whenever
available. The pair lines meet in
the opposite pair's segment and
outside the same-tail pair's segment.
Indeed the ray from the same-tail
pair's hull vertex through its
interior member exits the triangle
through the opposite pair's
segment, after the interior point.
The same affine construction works,
now placing the two pairs in their
specified opposite and same tails.

For the remaining situation, property 3
gives a corner \(P\) on the two target
lines of the opposite-tail pair.
Their two contact slots on the
repeated source line can in fact be
filled by nearby points in a
common open interval, in the order of
their prescribed blocks. Choose a
point in a strict gap between the
old blocks there, distinct from the
intersection of the two repeated
lines. A missing old block just
leaves a half-line or the whole line
available for this choice. In the
target take points \(C,D\) for the
same-tail pair so \(P,C,D\) are
noncollinear. Take an origin \(O'\)
on \(CD\) outside \(CD\)'s point
segment. Vary the line from \(O'\)
near \(O'P\). Its two intersections
close to \(P\) on the corner lines
occur in either relative order,
as seen by pivoting through the
original coincidence at \(P\).
More explicitly, choose \(O'\) away
from the corner lines. In a
chart through \(P\) with the
\(O'P\) line horizontal, the crossing
parameters on a nearby line
differ to first order by a nonzero
multiple of its displacement at \(P\),
since the two corner lines have
different directions transverse
to \(O'P\). This lets either contact
be nearer \(O'\).
Map the two pair lines to the two
repeated lines, sending \(O'\) to
their intersection. Use the first
axial scale to make the close contacts
approach the chosen point in the gap,
with the order of their two blocks.
Independently place the same-tail
pair far away on its line by
the other axial scale. This
matches all four contacts.

The layouts and waiting slots in
all cases have strict separations.
If a moved receiver coincides with
its matched line, pivot the matching
shore about the already assigned
point on each of its supports, as in
Lemma~\ref{lem:corners}. Additional
generic perturbations preserve every
required contact rule. Rational choices
are available throughout.
\end{proof}

\section{Recognition for the original problem}\label{sec:recognition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply the polynomial line-order reduction
of~\cite{orders}. It returns a simple contact
carrier of maximum degree four or a
local rejection. Its equivalence includes
initial overlapping segments or coincident supports:
the forest of interval overlaps on a
common line is separated by a small
perturbation along its trees, and an
open-order generic layout is lifted
with private overlap marks. This
retains exactly the original marked
incidences. An empty edge, if allowed,
can be represented by its own segment
away from all marks.

For carriers, first divide into
connected components. A support of
degree at most two can be peeled and
later restored. In a drawing of the
restriction, choose the one or two
return contacts in the old supports'
open slots. In degree two they are
on different supports because the
carrier is simple. The joining line
can be generic and neither the
free case nor a split of size \(1,1\)
adds an order comparison between
different choices of direction.
This proves equivalence when peeling,
including isolated supports.

Now take a connected carrier with
minimum degree at least three.
If an essential cut has size one or
two, separate it and recur on each
induced shore. The cut theorem
of~\cite[Theorem 1]{cuts} supplies
both directions and the assembly.
Thereafter suppose all essential
cuts have size at least three.
For any subset \(X\) with both
shores nonsingleton,
\[
 4|X|-2|E(X)|=|\delta(X)|+
       \sum_{x\in X}(4-\deg(x))\ge3 .
\]
The left side is even, hence at
least four. Thus every restriction
to a nonsingleton shore is
\((2,2)\)-sparse. If the whole
carrier has at most \(2|V|-2\)
edges, it too is \((2,2)\)-sparse:
for a subset omitting one vertex
delete its at least three edges,
and the singleton condition is
automatic. The sparsity
realization theorem of~\cite{sparse}
accepts all these profiles.
Otherwise the total degree deficit
from four is zero or two. The
carrier is entirely quartic or
has precisely two cubic supports.

If the minimum essential cut
has size three, it cannot have
all three contacts on one
receiver at either end. Removing
that receiver from its shore
would give a cut of size at
most one. When the remaining
shore is a singleton, its
degree would be at most one
instead. Therefore the three-cut
factorization of~\cite{cuts}
applies. Both shores are
\((2,2)\)-sparse and realizable.

If the minimum essential cut has
size four, its two shores in the
nearquartic case cannot each
contain one cubic support:
the parity of the cut would be odd.
Choose a smallest all-quartic
shore among the essential four-cuts.
Its induced graph is a Laman
circuit with four different cubic
ports as in Section 3. The other
shore receives at most two
contacts on each of its
supports, including when that
shore consists of the two adjacent
cubic supports. It is
\((2,2)\)-sparse. For a six-support
or larger circuit, use
Corollary~\ref{cor:alllarge}.
A circuit on four supports is
\(K_4\), and on five with these
degrees is the wheel.
Theorem~\ref{thm:small} supplies
these last cases. The entire
carrier is therefore realizable.

With no essential cut of size at most
four, a quartic carrier has
minimum essential cut at least
six by parity. Apply the
classification of~\cite[Theorem 1]{six}.
For two cubic supports use
Corollary~\ref{cor:nearquartic},
including its two small cases.

The smaller connected components
and cut shores at each recursion
are disjoint and strictly smaller.
A peeling step removes a support.
With the tiny base cases handled
directly these rules give at
most \(2n\) recursion nodes on
a carrier of \(n\) supports.
For a connected carrier find
the relevant minimum essential
cuts by deleting every candidate
set of at most four edges.
The resulting graph has at most
five components, so test unions
of components directly.
This detects the minimum cut
size when it is at most four
and finds the smallest indicated
all-quartic shore. The
\(O(n^4)\) edge sets per
node cost \(O(n)\) each
with the degree bound. The
remaining leaf decisions use
fixed finite tables or the
polynomial quartic classification.
The resulting decision bound is
polynomial in the original
hypergraph input size.
Each positive step has rational
choices. The construction gives
rational existence; this theorem
makes a polynomial claim for the
decision, without an output-coordinate
bit-length bound.
\end{proof}

\section{Checks}\label{sec:replay}

The deletion replay checks all 18
even-rewiring red bases, three
larger lifted examples and all
14 single-contact deletions of
the seven-support obstruction.
They verify 25,902 exact
point--segment incidences and
nonincidences. The two repeated
receiver controls exercise the
affine and the positive-chart
branches with exact literal
incidences.

For six-support Laman circuit
shores with four cubic ports,
the complement consists of one
path between the two nonports
and cycles on unused ports.
There are three possibilities
up to labels:
\(P_6\), \(P_3+C_3\), and
\(P_2+C_4\). For each, the
checker verifies two corners
for every one of its 729
profiles with full slot
assignments, using exact
rational lines. The small
replay separately checks the
nearquartic tables, the
triangle switches, and the
four- and five-support spectra.
The last port check verifies
the independent placements in
the fixed rational certificate
without a search. The decision
program accepts the original
hypergraph input. Its replay
compares all 1,944 full small
profiles to the fixed reference
tables before and after relabeling,
and exercises 19 input and
structural cases through the CLI.

From the repository root run
\begin{verbatim}
d=research/rank-four-segment-orders/three-contact-cuts/pairing-caps
out=$(mktemp -d)
python3 -B "$d/replay.py" > "$out/results.json"
cmp "$d/results.json" "$out/results.json"
python3 -B "$d/small_boundary.py" > "$out/small.json"
cmp "$d/small-results.json" "$out/small.json"
python3 -B "$d/repeated_controls.py" > "$out/repeated.json"
cmp "$d/repeated-results.json" "$out/repeated.json"
python3 -B "$d/small_port_types.py" > "$out/ports.json"
cmp "$d/port-results.json" "$out/ports.json"
python3 -B "$d/recognition_replay.py" > "$out/decision.json"
cmp "$d/recognition-results.json" "$out/decision.json"
p="$d/port-certificates.json"
r="$d/pdf-review"
python3 -B "$r/check_ports.py" "$p" \
  --negative-controls > "$out/checked-ports.json"
cmp "$d/pdf-review/port-results.json" "$out/checked-ports.json"
python3 -B "$r/check_ray_coverage.py" "$p" > "$out/checked-rays.json"
cmp "$d/pdf-review/ray-results.json" "$out/checked-rays.json"
lake env lean -DwarningAsError=true "$d/PairingCaps.lean"
\end{verbatim}
Lean checks the degree-sum parity consequences
and strict positivity on the segment between
the opposite rays. The deletion, structure
and full gluing results are written proofs.

\paragraph{AI use.}
GPT-6.2 Astra helped establish the cut
uncrossing and cycle-square reduction,
independently checked the manuscript
and audited the recognizer.
GPT-6.2 Sol worked on the deletion,
gluing and recognition arguments and
prepared the exact replay and manuscript.

\end{document}